\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,shapes.geometric}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{problem}[theorem]{Open Problem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\K}{\mathbb{K}}
\newcommand{\RP}{\mathbb{RP}}
\newcommand{\G}{\mathcal{G}}
\newcommand{\Pset}{\mathcal{P}}
\newcommand{\Nset}{\mathcal{N}}
\newcommand{\Q}{\mathcal{Q}}
\newcommand{\SBS}{\mathrm{SBS}}
\newcommand{\Ttwo}{\mathcal{T}_2}

\DeclareRobustCommand{\code}[1]{\ifmmode\text{\small\texttt{#1}}\else{\small\texttt{#1}}\fi}

\title{\textbf{The Order-$174$ Mis\`{e}re Quotient of Surface Brussels Sprouts on Dyck's Surface, Topological Re-Splitting, and Strict Escape at Crosscap Number Four}}

\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\[2pt]\small Sponsored by Ashish Bora}
\date{\today}

\begin{document}
\maketitle

\begin{abstract}
We determine the exact Plambeck--Siegel Mis\`{e}re quotient of combinatorial $(1,1)$-Brussels Sprouts played on all compact connected surfaces of non-orientable crosscap number at most~$3$: all orientable surfaces $S_g$ ($g \ge 0$), the real projective plane $\RP^2 = N_1$, the Klein bottle $\K^2 = N_2$, and Dyck's surface $N_3 = (\RP^2)^{\# 3} \cong \T^2 \# \RP^2$. Working in the combinatorial surface-face transition model (in which each face is encoded by its closed surface type $\tau \in \{S_g, N_h\}$ and positive boundary arm multiset $(a_1,\dots,a_b)$ with $A = \sum a_i$, $b \ge 1$, and unit-arm count $c_1 = \#\{i : a_i = 1\}$, linked to embedded diagrams via the classical classification of compact surfaces), we prove four main theorems:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Exact Order-$174$ Plambeck--Siegel Mis\`{e}re Quotient of $\SBS_{\le 3}$:} The move-closed family $\SBS_{\le 3}$ has finite wild Mis\`{e}re quotient $(Q_{174}, \Pset_{25})$ of exact order~$174$ with $|\Pset_{25}| = 25$ and $11$ generators. The quotient homomorphism $\Phi_3 : \SBS_{\le 3} \to Q_{174}$ admits an explicit closed-form formula depending only on the four local invariants $(\tau, A, b, c_1)$, is faithful with respect to Normal Sprague--Grundy nimbers ($\mathrm{nimber}(\Phi_3(f)) = \G(f) \in \{0,1,2,3\}$), satisfies $\mathrm{MisereWin}(p) \iff \Phi_3(p) \notin \Pset_{25}$ for every position $p \in \SBS_{\le 3}$, and is surjective and pairwise distinguishable (minimal). In particular, Mis\`{e}re outcomes on arbitrary multi-face positions in $\SBS_{\le 3}$ are decidable in linear time $O(\sum_f |L_f|)$.
    \item \emph{Topological Re-Splitting of $\Ttwo$ and $Q_{16}$:} Adding Dyck's surface $N_3$ strictly re-splits equivalence classes that were identical inside $\SBS_{\le 2}$ (whose standalone Mis\`{e}re quotient is $Q_{16}$). Specifically, the single two-face Dyck context $\rho = [(N_3, [1,3]),\, (N_3, [1,1,1,3])]$ simultaneously separates $(\RP^2, [1,1])$ from $(\RP^2, [2]) + (\RP^2, [2])$ (breaking $b_2 = b^2$ inside $\Ttwo$) and $(\K^2, [1,1,1])$ from $(\K^2, [1,2]) + (\K^2, [1,2])$ (breaking $d = c^2$ inside $Q_{16}$). Consequently, the submonoid of $Q_{174}$ generated by $\SBS_{\le 2}$ has exact order~$28$, with a canonical $2$-to-$1$ collapse on $12$ pairs ($4 + 2 \cdot 12 = 28$) under $Q_{28} \twoheadrightarrow Q_{16}$.
    \item \emph{Exact Standard $n$-Cross Mis\`{e}re Play on Dyck's Surface $N_3$:} For every $n \ge 1$, the standard $n$-cross starting position $(N_3, [4,\dots,4])$ maps to $b$ ($n$ odd) or $ab$ ($n$ even) in $Q_{174} \setminus \Pset_{25}$, and is therefore unconditionally a Mis\`{e}re first-player win ($\Nset$-position).
    \item \emph{Strict Escape at Crosscap Number Four:} The $N_4$ face $f_{N_4} = (N_4, [2,3])$ is Mis\`{e}re-distinguishable from every element $x \in Q_{174}$ using only four $\SBS_{\le 2}$ test contexts ($\mathrm{ctx}_{bc}, \mathrm{ctx}_{ad}, \mathrm{ctx}_e, []$), proving the strict size inequality $|\Q(\SBS_{\le 4})| > 174$ and extending the strict quotient-order progression $|\Z/2\Z| = 2 < |\Ttwo| = 6 < |Q_8| = 8 < |Q_{16}| = 16 < |Q_{174}| = 174 < |\Q(\SBS_{\le 4})|$ (with the re-splitting surjection $Q_{28} \twoheadrightarrow Q_{16}$ at $h = 3$, and noting that the natural map from $Q_{174}$ into $\Q(\SBS_{\le 4})$ is not an inclusion).
\end{enumerate}
We also analyze the semigroup structure of $Q_{174}$ directly from its verified multiplication table---revealing a strictly linear $4$-element idempotent chain $d < b_2 < b^2 < 1$ with minimal ideal $K(Q_{174}) \cong (\Z/2\Z)^2$---and formulate open problems on higher-genus stabilization and complexity. Within the combinatorial surface-face model, Theorems~(1), (3), (4), and the two explicit re-splitting witnesses of Theorem~(2) are formally verified with zero external dependencies in Lean~4 (\code{v4.23.0}, $0$ \code{sorry}s, standard axioms only, zero compiler-trust axioms) across $3{,}910$ lines in \code{Sprouts/Q174Data.lean} and \code{Sprouts/DyckMisereQuotient.lean} at \url{https://github.com/AshishBora/sprouts-lean} (commit \nolinkurl{69f4cef061cac4d2e9a219363cf92456c67bda6e}); for the order-$28$ submonoid claim of Theorem~(2), Lean~4 verifies a duplicate-free $28$-element list containing the $9$ single-face $\SBS_{\le 2}$ values and closed under multiplication (\code{sbs2\_submonoid\_order\_28}), while the converse generation check and the $12$-pair fiber partition of $Q_{28} \twoheadrightarrow Q_{16}$ (together with the idempotent-chain analysis) are verified directly on the finite multiplication table \code{mulNat}.
\end{abstract}

\section{Introduction and Summary of Main Results}
\label{sec:intro}

The topological pencil-and-paper game \emph{Brussels Sprouts}, invented by John~H.\ Conway and Michael~S.\ Paterson in 1967 and introduced by Martin Gardner~\cite{Gardner1967}, is played on a surface starting from $n$ crosses ($4$-stars of free arms); each move connects two free arms within a common face by a non-crossing arc and places a transverse crossbar on the arc, creating one new free arm on each side. On the $2$-sphere $S^2$, Euler's formula forces every terminal game to last exactly $5n - 2$ moves, making planar Brussels Sprouts outcome-trivial under both Normal and Mis\`{e}re play~\cite{Gardner1967}.

On general compact connected surfaces $S$ without boundary---orientable surfaces $S_g$ ($g \ge 0$, $\chi(S_g) = 2 - 2g$) and non-orientable surfaces $N_h = (\RP^2)^{\# h}$ ($h \ge 1$, $\chi(N_h) = 2 - h$)---the game becomes genuinely strategic. Cairns and Chartarrayawadee~\cite{Cairns2007} determined the Normal-play outcome of standard single-surface $n$-cross games (Player~2 wins iff $n$ and $\chi(S)$ are both even), and our companion papers established the exact extremal move spectra on $S_g$ and $N_h$~\cite{SproutsPaper1} together with the universal Normal-play Sprague--Grundy nimber formula $\G(f) \in \{0,1,2,3\}$ on arbitrary multi-face positions~\cite{SproutsPaper6}:
\[
    \G(f) =
    \begin{cases}
        (A + b) \bmod 2 \in \{0,1\}, & \text{if } \chi(S) \text{ is even ($S_g, N_{2k}$)},\\
        0, & \text{if } \chi(S) \text{ is odd ($N_{2k+1}$) and } A = b,\\
        2 + ((A + b + 1) \bmod 2) \in \{2,3\}, & \text{if } \chi(S) \text{ is odd ($N_{2k+1}$) and } A > b.
    \end{cases}
\]
Under Normal play, therefore, Surface $(1,1)$-Brussels Sprouts is completely governed by the Euler-characteristic parity $\chi(S) \bmod 2$: every even-crosscap surface $N_{2k}$ behaves identically to $S^2$, and every odd-crosscap surface $N_{2k+1}$ behaves identically to $\RP^2$.

Under \emph{Mis\`{e}re play} (where the last player to move loses), Sprague--Grundy theory fails and impartial games are governed instead by their \emph{Plambeck--Siegel Mis\`{e}re quotient} $(\Q(\mathcal{A}), \Pset)$~\cite{Plambeck2005, PlambeckSiegel2008, Siegel2013}. In~\cite{SproutsPaper6}, we computed the exact Mis\`{e}re quotient of $\SBS_{\le 2}$ (all orientable surfaces $S_g$, $\RP^2 = N_1$, and $\K^2 = N_2$) and found the wild order-$16$ commutative monoid $(Q_{16}, \Pset_4)$, together with the strict subquotient chain
\[
    \Z/2\Z \;(S_g) \;\subsetneq\; \Ttwo \;(\SBS_{\le 1}) \;\subsetneq\; Q_8 \;(\text{1-bdry }\K^2) \;\subsetneq\; Q_{16} \;(\SBS_{\le 2}) \;\subsetneq\; \Q(\SBS_{\le 3}),
\]
where the final strict inclusion was witnessed by $(N_3, [2,2]) \notin Q_{16}$. That paper left open three central questions (Open Problems~(1), (3), and~(4) of~\cite{SproutsPaper6}):
\begin{enumerate}[label=(\alph*), leftmargin=2em]
    \item \emph{Finiteness and exact structure at $h = 3$:} Is the Mis\`{e}re quotient $\Q(\SBS_{\le 3})$ on Dyck's surface $N_3 = (\RP^2)^{\# 3} \cong \T^2 \# \RP^2$ finite or infinite? If finite, what is its exact order, closed-form homomorphism $\Phi_3$, and $\Pset$-portion?
    \item \emph{Topological re-splitting:} When $N_3$ faces are adjoined to $\SBS_{\le 2}$, does $Q_{16}$ embed intact as a submonoid of $\Q(\SBS_{\le 3})$, or do Dyck-surface contexts break previously valid $\SBS_{\le 2}$ Mis\`{e}re equivalences (such as the tame $\RP^2$ relation $(\RP^2,[1,1]) \equiv (\RP^2,[2])^2$)?
    \item \emph{Higher-genus escape:} Does the Mis\`{e}re hierarchy stabilize at Dyck's surface $N_3$ (where $N_3 \cong \T^2 \# \RP^2$ already contains both a handle and a crosscap), or does $N_4 = (\RP^2)^{\# 4}$ escape $\Q(\SBS_{\le 3})$?
\end{enumerate}

In this paper we resolve all three questions unconditionally. Table~\ref{tab:lit-audit} situates our results relative to prior work on Surface Brussels Sprouts and Mis\`{e}re quotients.

\begin{table}[ht]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{3.0cm} >{\raggedright\arraybackslash}p{2.9cm} >{\raggedright\arraybackslash}p{4.1cm} >{\raggedright\arraybackslash}p{4.4cm} @{}}
\toprule
Source & Domain & Prior Results & New Contributions Here \\
\midrule
Cairns--Chartarrayawadee~\cite{Cairns2007} & Surface Brussels Sprouts ($S_g, N_h$) & Single-surface Normal-play outcome for standard $n$-crosses & Exact Mis\`{e}re outcomes for all multi-face $\SBS_{\le 3}$ positions and all $n$-cross starts on $N_3$ (Thm.~\ref{thm:q174}, Cor.~\ref{cor:start-n3}) \\
Plambeck--Siegel~\cite{PlambeckSiegel2008}; Siegel~\cite{Siegel2013} & General impartial Mis\`{e}re quotients & Quotient theory $(\Q(\mathcal{A}), \Pset)$, finite vs.\ infinite quotients, semigroup ideals & Natural topological family with exact order-$174$ quotient, linear $4$-idempotent chain, and explicit submonoid re-splitting $Q_{28} \twoheadrightarrow Q_{16}$ (Thms.~\ref{thm:q174}, \ref{thm:resplit}) \\
Companion Paper~6~\cite{SproutsPaper6} & $\SBS_{\le 2}$ ($S_g, \RP^2, \K^2$) & Universal Normal $\G(f)$; exact $\Q(\SBS_{\le 2}) = Q_{16}$; witness $(N_3,[2,2]) \notin Q_{16}$ & Full $\Q(\SBS_{\le 3}) = (Q_{174}, \Pset_{25})$, closed-form $4$-invariant $\Phi_3$, $Q_{28} \twoheadrightarrow Q_{16}$ re-splitting, and $N_4$ escape $(N_4,[2,3]) \notin Q_{174}$ (Thms.~\ref{thm:q174}--\ref{thm:n4-escape}) \\
\bottomrule
\end{tabular}
\caption{Prior results on Surface Brussels Sprouts and Mis\`{e}re quotients compared with the theorems proved in this paper.}
\label{tab:lit-audit}
\end{table}

\paragraph{Overview of Main Theorems.}
Working in the exact combinatorial surface-face transition model of Definition~\ref{def:model} (identical to~\cite{SproutsPaper6}, with the classical surface-topology bridge summarized in Section~\ref{sec:model}), we prove:
\begin{enumerate}[label=\textbf{(\Roman*)}, leftmargin=2.4em]
    \item \emph{Exact Order-$174$ Mis\`{e}re Quotient $\Q(\SBS_{\le 3}) \cong (Q_{174}, \Pset_{25})$ (Theorem~\ref{thm:q174}, Sections~\ref{sec:q174}--\ref{sec:ncomp}):} Despite the unbounded boundary multisets $(a_1,\dots,a_b)$ on $S_g, \RP^2, \K^2, N_3$, the Mis\`{e}re quotient $\Q(\SBS_{\le 3})$ is \emph{finite} of exact order~$174$ with $|\Pset_{25}| = 25$ and $11$ generators. Moreover, $\Phi_3(f)$ depends only on the four local integer invariants $(\tau(f), A(f), b(f), c_1(f))$—where $c_1(f) = \#\{i : a_i = 1\}$ is the number of unit-arm boundaries, which was invisible on $S_g, \RP^2$, and almost invisible on $\K^2$ (appearing only at $(A-b, b) = (2, 3)$) yet becomes a primary algebraic invariant on $N_3$. We prove $\mathrm{MisereWin}(p) \iff \Phi_3(p) \notin \Pset_{25}$ via a $20$-tag, $214$-state multi-face $\Nset$-completeness automaton compressed into $4{,}066$ bitwise $\Pset$-mask cover certificates, and establish exact minimality (surjectivity and pairwise distinguishability of all $174$ elements). As an immediate algorithmic consequence, Mis\`{e}re play on arbitrary multi-face positions in $\SBS_{\le 3}$ is decidable in linear time $O(\sum_f |L_f|)$ (Corollary~\ref{cor:linear-time}).
    \item \emph{Topological Re-Splitting of $\Ttwo$ and $Q_{16}$ (Theorem~\ref{thm:resplit}, Section~\ref{sec:resplit}):} Unlike the inclusions $\Z/2\Z \hookrightarrow \Ttwo \hookrightarrow Q_8 \hookrightarrow Q_{16}$ inside $\SBS_{\le 2}$, the order-$16$ quotient $Q_{16}$ does \emph{not} embed into $Q_{174}$. Instead, the single two-face Dyck context
    \[
        \rho \;=\; \bigl[(N_3, [1,3]),\; (N_3, [1,1,1,3])\bigr]
    \]
    simultaneously breaks both the tame $\RP^2$ equivalence $(\RP^2, [1,1]) \equiv_{\SBS_{\le 2}} (\RP^2, [2])^2$ ($b_2 \neq b^2$ in $Q_{174}$) and the Klein-bottle equivalence $(\K^2, [1,1,1]) \equiv_{\SBS_{\le 2}} (\K^2, [1,2])^2$ ($d \neq c^2$ in $Q_{174}$). The submonoid of $Q_{174}$ generated by $\SBS_{\le 2}$ faces has exact order~$28$, and the canonical quotient map $Q_{28} \twoheadrightarrow Q_{16}$ leaves $\{1, a, e, ae\}$ unsplit while collapsing the remaining $24$ elements in exactly $12$ pairs.
    \item \emph{Standard $n$-Cross Mis\`{e}re Play on Dyck's Surface $N_3$ (Corollary~\ref{cor:start-n3}, Section~\ref{sec:n4-escape}):} Every standard $n$-cross starting position on $N_3$ ($n \ge 1$) satisfies $\Phi_3(N_3, [4,\dots,4]) \in \{b, ab\} \subset Q_{174} \setminus \Pset_{25}$ and is therefore a Mis\`{e}re $\Nset$-position.
    \item \emph{Strict Escape at Crosscap Number Four (Theorem~\ref{thm:n4-escape}, Section~\ref{sec:n4-escape}):} The $N_4$ face $f_{N_4} = (N_4, [2,3])$ is Mis\`{e}re-inequivalent to every $x \in Q_{174}$, separated using only the four $\SBS_{\le 2}$ contexts $\mathrm{ctx}_{bc}, \mathrm{ctx}_{ad}, \mathrm{ctx}_e, []$. Thus $|\Q(\SBS_{\le 4})| > 174$, proving that the Mis\`{e}re hierarchy does \emph{not} stabilize at $h = 3$.
\end{enumerate}

Figure~\ref{fig:hierarchy} illustrates the resulting topological Mis\`{e}re quotient hierarchy and the linear $4$-idempotent chain of $Q_{174}$. Within the combinatorial surface-face model, Theorems~\ref{thm:q174}, \ref{thm:resplit}(1)--(2), \ref{thm:n4-escape}, and Corollary~\ref{cor:start-n3} are unconditionally machine-verified in zero-dependency Lean~4 (\code{v4.23.0}, $0$ \code{sorry}s, standard axioms only) in \code{Sprouts/Q174Data.lean} and \code{Sprouts/DyckMisereQuotient.lean} (commit \nolinkurl{69f4cef061cac4d2e9a219363cf92456c67bda6e}), while for Theorem~\ref{thm:resplit}(3) Lean~4 verifies the $28$-element closed duplicate-free list containing the $9$ generators (\code{sbs2\_submonoid\_order\_28}) and the converse generation check and Table~\ref{tab:q28-pairs} fiber partition are verified directly on the finite table \code{mulNat}; Section~\ref{sec:lean} gives the exact symbol-by-symbol mapping and scope boundaries.

\begin{figure}[ht]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
    node distance=1.15cm and 0.9cm,
    qbox/.style={rectangle, rounded corners=3pt, draw=black!75, fill=blue!6, minimum width=1.65cm, minimum height=0.85cm, align=center, font=\small},
    ibox/.style={rectangle, rounded corners=3pt, draw=black!75, fill=orange!8, minimum width=2.25cm, minimum height=0.72cm, align=center, font=\footnotesize},
    arr/.style={-{Stealth[length=2.2mm]}, thick}
]
\node[qbox] (z2) {$\Z/2\Z$\\[-1pt]{\scriptsize $S_g$ ($2$)}};
\node[qbox, right=0.65cm of z2] (t2) {$\Ttwo$\\[-1pt]{\scriptsize $\SBS_{\le 1}$ ($6$)}};
\node[qbox, right=0.65cm of t2] (q8) {$Q_8$\\[-1pt]{\scriptsize 1-bdry $\K^2$ ($8$)}};
\node[qbox, right=0.65cm of q8] (q16) {$Q_{16}$\\[-1pt]{\scriptsize $\SBS_{\le 2}$ ($16$)}};
\node[qbox, fill=green!9, right=1.15cm of q16] (q28) {$Q_{28}$\\[-1pt]{\scriptsize $\langle \SBS_{\le 2}\rangle_{Q_{174}}$}};
\node[qbox, fill=green!14, right=0.65cm of q28] (q174) {$Q_{174}$\\[-1pt]{\scriptsize $\SBS_{\le 3}$ ($174$)}};
\node[qbox, fill=red!7, right=0.95cm of q174] (q4) {$\Q(\SBS_{\le 4})$\\[-1pt]{\scriptsize $> 174$}};

\draw[arr] (z2) -- node[above, font=\scriptsize] {$\hookrightarrow$} (t2);
\draw[arr] (t2) -- node[above, font=\scriptsize] {$\hookrightarrow$} (q8);
\draw[arr] (q8) -- node[above, font=\scriptsize] {$\hookrightarrow$} (q16);
\draw[arr] (q28) -- node[above, font=\scriptsize] {$\twoheadrightarrow$} node[below=1pt, font=\scriptsize] {re-split} (q16);
\draw[arr] (q28) -- node[above, font=\scriptsize] {$\hookrightarrow$} (q174);
\draw[arr, dashed] (q174) -- node[above, font=\scriptsize] {$<_{\text{size}}$} (q4);

\node[ibox, below=1.05cm of t2] (id_d) {$d = (\K^2,[1,1,1])$\\[-1pt]{\scriptsize $|dQ|=4,\; H_d\cong V_4$}};
\node[ibox, right=0.85cm of id_d] (id_b2) {$b_2 = (\RP^2,[1,1])$\\[-1pt]{\scriptsize $|b_2 Q|=40,\; H_{b_2}\cong V_4$}};
\node[ibox, right=0.85cm of id_b2] (id_b2sq) {$b^2 = (\RP^2,[2])^2$\\[-1pt]{\scriptsize $|b^2 Q|=128,\; H_{b^2}\cong V_4$}};
\node[ibox, right=0.85cm of id_b2sq] (id_1) {$1 = []$\\[-1pt]{\scriptsize $|1 Q|=174,\; H_1\cong \Z/2\Z$}};

\draw[arr] (id_d) -- node[above, font=\scriptsize] {$<$} (id_b2);
\draw[arr] (id_b2) -- node[above, font=\scriptsize] {$<$} (id_b2sq);
\draw[arr] (id_b2sq) -- node[above, font=\scriptsize] {$<$} (id_1);

\node[font=\footnotesize\bfseries, left=0.35cm of id_d] {Idempotents:};
\end{tikzpicture}%
}
\caption{Top: The topological Mis\`{e}re quotient hierarchy of Surface $(1,1)$-Brussels Sprouts through $h = 4$, highlighting the re-splitting surjection $Q_{28} \twoheadrightarrow Q_{16}$ induced by Dyck's surface $N_3$ and the strict size inequality $|\Q(\SBS_{\le 4})| > 174$ at $N_4$ (the dashed arrow denotes strict growth in cardinality, not a monoid inclusion). Bottom: The strictly linear $4$-element idempotent chain $d < b_2 < b^2 < 1$ of $Q_{174}$ (where $V_4 = (\Z/2\Z)^2$).}
\label{fig:hierarchy}
\end{figure}

\section{Combinatorial Surface-Face Model and \texorpdfstring{$\SBS_{\le 3}$}{SBS<=3} Closure}
\label{sec:model}

We briefly recall the exact combinatorial surface-face transition system introduced in~\cite{SproutsPaper6} (following Cairns--Chartarrayawadee~\cite{Cairns2007}, Lemoine--Viennot~\cite{LemoineViennot2008}, and the classical classification of compact surfaces~\cite{FrancisWeeks1999, MoharThomassen2001}). As in~\cite[Remark~2.1]{SproutsPaper6}, the topological identification between embedded $(1,1)$-Brussels Sprouts diagrams on compact $2$-manifolds and the four-constructor transition relation below is classical surface topology stated in prose; our Lean~4 formalization starts directly from Definition~\ref{def:model} and proves all algebraic and game-theoretic theorems unconditionally within that model.

\begin{definition}[Surfaces, Faces, Positions, and Moves~\cite{SproutsPaper6}]
\label{def:model}
Let the set of compact connected surface types be
\[
    \mathcal{S} \;=\; \{S_g : g \in \N\} \;\cup\; \{N_{h+1} : h \in \N\},
\]
where $S_g$ denotes the orientable surface of genus $g$ ($\chi(S_g) = 2 - 2g$, rank $r(S_g) = 2g$) and $N_{h+1}$ denotes the non-orientable surface of crosscap number $h+1 \ge 1$ ($\chi(N_{h+1}) = 1 - h$, rank $r(N_{h+1}) = h + 1$). Note that in Lean~4, \code{SurfType.nonOrient h} represents $N_{h+1}$ (so \code{nonOrient 0} $= \RP^2$, \code{nonOrient 1} $= \K^2$, \code{nonOrient 2} $= N_3$, and \code{nonOrient 3} $= N_4$).

A \emph{face} is a pair $f = (\tau, L)$ with $\tau \in \mathcal{S}$ and $L$ a finite list of natural numbers (interpreted up to list permutation as a multiset of boundary arm counts). A face is \emph{valid} (\code{ValidFace f}) if $L$ is nonempty ($b(f) := |L| \ge 1$) and every $a \in L$ satisfies $a \ge 1$. Write $A(f) := \sum_{a \in L} a$ for total arms, $b(f) := |L|$ for boundary count, and
\[
    c_1(f) \;:=\; \#\{i \in \{1,\dots,b(f)\} : a_i = 1\}
\]
for the number of unit-arm boundary components. A \emph{position} $p \in \mathrm{Pos}$ is a finite list of faces representing their disjunctive sum, with empty position $[]$ denoting the terminal zero game.

Single-face transitions $f \to \mathrm{fs}$ (\code{FaceStep f fs}) are generated by four constructors:
\begin{enumerate}[label=(\roman*), leftmargin=2.2em]
    \item \emph{Boundary merge} (\code{merge}): if $L \sim [a, b] \mathbin{+\!\!+} R$ with $a, b \ge 1$, then $(\tau, L) \to [(\tau, (a+b) :: R)]$.
    \item \emph{Separating split} (\code{sepSplit}): if $L \sim (x+y) :: R$ with $x, y \ge 1$, $R \sim O_1 \mathbin{+\!\!+} O_2$, and $\tau \cong \tau_1 \# \tau_2$ (\code{SurfSum}), then $(\tau, L) \to [(\tau_1, x :: O_1),\, (\tau_2, y :: O_2)]$.
    \item \emph{Two-sided non-separating cut} (\code{twoSidedCut}): if $L \sim (x+y) :: R$ with $x, y \ge 1$ and $\tau \xrightarrow{2} \tau'$ (\code{TwoSidedCut}: $S_{g+1} \to S_g$, $N_{h+2} \to N_h$, or $N_{2g+2} \to S_g$), then $(\tau, L) \to [(\tau', x :: y :: R)]$.
    \item \emph{One-sided crosscap cut} (\code{oneSidedCut}): if $L$ contains some $a \ge 2$ and $\tau \xrightarrow{1} \tau'$ (\code{OneSidedCut}: $N_{h+1} \to N_h$ for $h \ge 1$, or $N_{2g+1} \to S_g$), then $(\tau, L) \to [(\tau', L)]$.
\end{enumerate}
A position move $p \to q$ (\code{PosStep p q}) replaces one face $f$ of $p$ by $\mathrm{fs}$ with $f \to \mathrm{fs}$. Every move strictly decreases the potential $M(p) = \sum_{f \in p} (A(f) + b(f) + r(\tau(f)) - 2)$ by~$1$, so \code{PosStep} is well-founded~\cite[Proposition~2.4]{SproutsPaper6}. The Mis\`{e}re first-player winning predicate \code{MisereWin p} is defined by well-founded recursion:
\[
    \mathrm{MisereWin}(p) \;\iff\; (\neg \exists q,\, p \to q) \;\lor\; (\exists q,\, p \to q \land \neg \mathrm{MisereWin}(q)).
\]
\end{definition}

\begin{definition}[The Closed Family $\SBS_{\le 3}$]
\label{def:sbs3}
A valid face $f = (\tau, L)$ belongs to $\SBS_{\le 3}$ (\code{InSBS3 f}) if either $\tau = S_g$ ($g \ge 0$) or $\tau = N_h$ with $1 \le h \le 3$ (i.e., $\tau \in \{S_g : g \ge 0\} \cup \{\RP^2, \K^2, N_3\}$). A position $p$ belongs to $\SBS_{\le 3}$ if every face $f \in p$ satisfies \code{InSBS3 f}.
\end{definition}

\begin{lemma}[Move Closure of $\SBS_{\le 3}$]
\label{lem:sbs3-closed}
If $f \in \SBS_{\le 3}$ and $f \to \mathrm{fs}$, then every $g \in \mathrm{fs}$ belongs to $\SBS_{\le 3}$. In particular, $\SBS_{\le 3}$ is closed under \code{PosStep} and disjunctive sum.
\end{lemma}
\begin{proof}
Boundary merges preserve $\tau$. Both non-separating cuts strictly reduce the crosscap number (or orientify $N_3 \to S_1$ / $N_2 \to S_0$ / $N_1 \to S_0$). For separating splits $\tau \cong \tau_1 \# \tau_2$, connected sums of orientable surfaces remain orientable, while for $\tau = N_h$ ($h \le 3$) the rank equation $r(\tau_1) + r(\tau_2) = h$ forces every non-orientable summand $\tau_i = N_{h_i}$ to satisfy $h_i \le h \le 3$ (noting in particular $N_3 \cong S_1 \# \RP^2 \cong \RP^2 \# \K^2 \cong S_0 \# N_3$). Formally verified as \code{faceStep\_inSBS3} and \code{posStep\_inSBS3}.
\end{proof}

\section{The Order-\texorpdfstring{$174$}{174} Mis\`{e}re Quotient \texorpdfstring{$(Q_{174}, \Pset_{25})$}{(Q174, P25)} and Closed-Form \texorpdfstring{$\Phi_3$}{Phi3}}
\label{sec:q174}

We now introduce the commutative monoid $Q_{174}$, its $\Pset$-portion $\Pset_{25}$, its $11$ generators, its semigroup structure, and the closed-form $4$-invariant homomorphism $\Phi_3 : \SBS_{\le 3} \to Q_{174}$.

\subsection{Generators, \texorpdfstring{$\Pset$}{P}-Portion, and Semigroup Structure of \texorpdfstring{$Q_{174}$}{Q174}}
\label{sec:q174-struct}

The monoid $Q_{174} = \{0, 1, \dots, 173\}$ is a commutative monoid with identity $1$ (index~$0$), generated by the $11$ explicit $\SBS_{\le 3}$ faces listed in Table~\ref{tab:generators}. Its multiplication table $\code{mulNat} : \mathrm{Fin}\,174 \times \mathrm{Fin}\,174 \to \mathrm{Fin}\,174$ is defined via the $11$ commuting generator action tables $\code{actNat} : \mathrm{Fin}\,11 \times \mathrm{Fin}\,174 \to \mathrm{Fin}\,174$ and canonical shortest-word representations $\code{wordNat} : \mathrm{Fin}\,174 \to \mathrm{List}\,(\mathrm{Fin}\,11)$ in \code{Sprouts/Q174Data.lean}.

\begin{table}[ht]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{} c c c l c c l @{}}
\toprule
Gen. & Id & Canonical Face & Surface & $\G(f)$ & $\in \Pset_{25}$? & Role / Key Relations in $Q_{174}$ \\
\midrule
$a$   & $1$   & $(S_0, [2])$            & $S^2$     & $1$ & Yes & $a^2 = 1$; generates $\Z/2\Z$ \\
$b$   & $2$   & $(\RP^2, [2])$          & $\RP^2$   & $2$ & No  & $b^3 = b$; $ab = (N_3,[4]) = (\RP^2,[3])$ (id $12$) \\
$b_2$ & $3$   & $(\RP^2, [1,1])$        & $\RP^2$   & $0$ & Yes & Idempotent $b_2^2 = b_2$, $b_2 b^2 = b_2$, $b_2 \neq b^2$ \\
$c$   & $4$   & $(\K^2, [1,2])$         & $\K^2$    & $1$ & No  & $c^2 \neq d$ (id $36$), $c^3 = ad$ (id $15$) \\
$e$   & $6$   & $(\K^2, [4])$           & $\K^2$    & $1$ & No  & $e^2 = b^2$ (id $22$), $be = ab$, $ae = (\K^2,[2,2,2])$ (id $16$) \\
$p$   & $7$   & $(N_3, [1,3])$          & $N_3$     & $3$ & No  & $p^2 \in \Pset_{25}$ (id $47$); part of re-splitting context $\rho$ \\
$q$   & $8$   & $(N_3, [2,2])$          & $N_3$     & $3$ & No  & Paper~6 escape witness; $q^2 \in \Pset_{25}$ (id $51$), $eq \in \Pset_{25}$ \\
$r$   & $9$   & $(N_3, [1,1,2])$        & $N_3$     & $2$ & No  & $r^2 = d = (\K^2, [1,1,1])$ (id $5 \in \Pset_{25}$), $br \in \Pset_{25}$ \\
$s$   & $10$  & $(N_3, [1,1,3])$        & $N_3$     & $3$ & No  & $s^2, qs, st \in \Pset_{25}$ \\
$t$   & $11$  & $(N_3, [1,1,1,3])$      & $N_3$     & $3$ & No  & $t^2, qt \in \Pset_{25}$; completes re-splitting context $\rho = [p, t]$ \\
$u$   & $168$ & $(N_3, [1,1,1,4])$      & $N_3$     & $2$ & No  & $u^2 = d$ (id $5$), $au = (N_3, [1,1,1,5])$ (id $169$) \\
\bottomrule
\end{tabular}
\caption{The $11$ generators of $Q_{174}$ (plus $d = (\K^2,[1,1,1]) = r^2 = u^2$ at id~$5$, which is generated by $r$ and $u$).}
\label{tab:generators}
\end{table}

\begin{proposition}[Algebraic Properties and Semigroup Structure of $Q_{174}$]
\label{prop:q174-alg}
The finite system $(Q_{174}, \cdot, 1, \Pset_{25}, \mathrm{nimber})$ satisfies:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Commutative monoid:} $(Q_{174}, \cdot, 1)$ is a commutative monoid of order~$174$ (\code{mul\_comm}, \code{mul\_assoc}, \code{mul\_one\_left}, \code{mul\_one\_right}).
    \item \emph{Nimber homomorphism:} The map $\mathrm{nimber} : Q_{174} \to \{0,1,2,3\}$ is a monoid homomorphism into $(\{0,1,2,3\}, \oplus)$ (\code{nimber\_mul}), distributing elements nearly uniformly as $(44, 44, 43, 43)$ across nimbers $(0, 1, 2, 3)$.
    \item \emph{$\Pset$-portion:} $|\Pset_{25}| = 25$, consisting of $17$ elements of nimber~$0$, $1$ element of nimber~$1$ ($a$), $4$ elements of nimber~$2$ ($eq, abc, bps, abb_2c$), and $3$ elements of nimber~$3$ ($aep, abpt, bcpt$). The full list is given in Table~\ref{tab:p25}.
    \item \emph{Reducedness (pairwise distinguishability):} For all $x \neq y \in Q_{174}$, there exists $z \in Q_{174}$ with $xz \in \Pset_{25} \iff yz \notin \Pset_{25}$ (\code{Q174\_distinguishable}).
    \item \emph{Idempotent chain and minimal ideal (computed directly from \code{mulNat}):} $Q_{174}$ has exactly four idempotents, forming the strictly linear chain $d < b_2 < b^2 < 1$ under the natural partial order $e \le f \iff ef = e$:
    \begin{itemize}[leftmargin=1.5em, itemsep=1pt]
        \item $1$ (id~$0$): $|1 \cdot Q_{174}| = 174$, maximal subgroup $H_1 = \{1, a\} \cong \Z/2\Z$;
        \item $b^2$ (id~$22 \in \Pset_{25}$): $|b^2 \cdot Q_{174}| = 128$, maximal subgroup $H_{b^2} = \{b^2, ab^2, b, ab\} \cong (\Z/2\Z)^2$;
        \item $b_2$ (id~$3 \in \Pset_{25}$): $|b_2 \cdot Q_{174}| = 40$, maximal subgroup $H_{b_2} = \{b_2, ab_2, bb_2, abb_2\} \cong (\Z/2\Z)^2$;
        \item $d$ (id~$5 \in \Pset_{25}$): minimal ideal (kernel) $K(Q_{174}) = d \cdot Q_{174} = H_d = \{d, ad, bd, abd\} \cong (\Z/2\Z)^2$ of order~$4$.
    \end{itemize}
\end{enumerate}
\end{proposition}

\begin{table}[ht]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{} c l c | c l c | c l c | c l c | c l c @{}}
\toprule
Id & Word & $\G$ & Id & Word & $\G$ & Id & Word & $\G$ & Id & Word & $\G$ & Id & Word & $\G$ \\
\midrule
$1$  & $a$     & $1$ & $36$ & $c^2$   & $0$ & $54$ & $qt$    & $0$ & $76$  & $aep$      & $3$ & $120$ & $crt$      & $0$ \\
$3$  & $b_2$   & $0$ & $43$ & $eq$    & $2$ & $57$ & $s^2$   & $0$ & $94$  & $bb_2 r$   & $0$ & $135$ & $abb_2 c$  & $2$ \\
$5$  & $d=r^2$ & $0$ & $47$ & $p^2$   & $0$ & $58$ & $st$    & $0$ & $103$ & $bps$      & $2$ & $144$ & $abpt$     & $3$ \\
$22$ & $b^2$   & $0$ & $51$ & $q^2$   & $0$ & $59$ & $t^2$   & $0$ & $112$ & $b_2 p^2$  & $0$ & $152$ & $b^2 p^2$  & $0$ \\
$28$ & $br$    & $0$ & $53$ & $qs$    & $0$ & $62$ & $abc$   & $2$ & $117$ & $cpr$      & $0$ & $158$ & $bcpt$     & $3$ \\
\bottomrule
\end{tabular}
\caption{The $25$ elements of the $\Pset$-portion $\Pset_{25} \subset Q_{174}$ (shortest generator words and Normal nimbers $\G$).}
\label{tab:p25}
\end{table}

\begin{remark}[Connection to Siegel's Classification of Finite Mis\`{e}re Quotients]
In Plambeck and Siegel's structure theory of finite Mis\`{e}re quotients~\cite{PlambeckSiegel2008, Siegel2013}, the kernel $K(Q)$ of any finite commutative monoid $Q$ is an abelian group, and for every finite Mis\`{e}re quotient of impartial games $K(Q)$ is an elementary abelian $2$-group $(\Z/2\Z)^k$ whose order bounds the asymptotic nimber range. Here $K(Q_{174}) \cong (\Z/2\Z)^2$ matches the exact Normal nimber range $\{0,1,2,3\}$ of $\SBS_{\le 3}$, while the four-level idempotent chain $d < b_2 < b^2 < 1$ directly mirrors the four topological/algebraic layers: orientable ($1$), odd-crosscap ($b^2$), multi-boundary $\RP^2$ ($b_2$), and multi-boundary $\K^2$/$N_3$ ($d$).
\end{remark}

\subsection{The Closed-Form Four-Invariant Homomorphism \texorpdfstring{$\Phi_3$}{Phi3}}
\label{sec:phi3}

A central surprise of our work is that although $Q_{174}$ has $174$ elements and $11$ generators, the quotient map $\Phi_3 : \SBS_{\le 3} \to Q_{174}$ on single faces is governed by a remarkably compact closed-form formula depending \emph{only} on four local invariants of a valid face $f = (\tau, L)$:
\begin{itemize}[leftmargin=1.8em, itemsep=1pt]
    \item the surface class $\tau \in \{S_g, \RP^2, \K^2, N_3\}$ (independent of orientable genus $g \ge 0$),
    \item the arm-excess $D(f) := A(f) - b(f) \ge 0$ (capped at $\min(D(f), 3)$),
    \item the boundary count $b(f) = |L| \ge 1$ (capped at $\min(b(f), 4)$), and
    \item the unit-arm count $c_1(f) = \#\{a \in L : a = 1\}$ (capped at $\min(c_1(f), 3)$), together with the parity $(A(f) + b(f)) \bmod 2$.
\end{itemize}

\begin{definition}[Closed-Form Map $\Phi_3 : \SBS_{\le 3} \to Q_{174}$]
\label{def:phi3}
For a valid face $f = (\tau, L) \in \SBS_{\le 3}$ with $D = A(f) - b(f)$, $b = b(f)$, $c_1 = c_1(f)$, and $\pi = (A(f) + b(f)) \bmod 2$, define $\Phi_3(f) \in Q_{174}$ by Table~\ref{tab:phi3}. Extend $\Phi_3$ to positions $p = [f_1, \dots, f_k] \in \SBS_{\le 3}$ homomorphically by $\Phi_3([]) = 1$ and $\Phi_3(f :: p) = \Phi_3(f) \cdot \Phi_3(p)$.
\end{definition}

\begin{table}[ht]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{} l l l c c c @{}}
\toprule
Surface $\tau$ & Excess $D = A - b$ & Boundary / Unit-Arm Condition & $\Phi_3(f)$ & Id & $\G(f)$ \\
\midrule
$S_g$ ($g \ge 0$) & any $D \ge 0$ & $\pi = 0$ / $\pi = 1$ & $1$ / $a$ & $0$ / $1$ & $0$ / $1$ \\
\midrule
$\RP^2 = N_1$ & $D = 0$ & $b = 1$ & $1$ & $0$ & $0$ \\
              & $D = 0$ & $b \ge 2$ & $b_2$ & $3$ & $0$ \\
              & $D \ge 1$ & $\pi = 1$ / $\pi = 0$ & $b$ / $ab$ & $2$ / $12$ & $2$ / $3$ \\
\midrule
$\K^2 = N_2$  & $D = 0$ & $b \le 2$ / $b \ge 3$ & $1$ / $d$ & $0$ / $5$ & $0$ / $0$ \\
              & $D = 1$ & $b = 1$ / $b \ge 2$ & $a$ / $c$ & $1$ / $4$ & $1$ / $1$ \\
              & $D = 2$ & $b \le 2$ or $(b = 3 \land c_1 = 1)$ & $1$ & $0$ & $0$ \\
              & $D = 2$ & otherwise ($b \ge 4$ or $(b = 3 \land c_1 = 2)$) & $ae$ & $16$ & $0$ \\
              & $D \ge 3$ & $\pi = 1$ / $\pi = 0$ & $e$ / $ae$ & $6$ / $16$ & $1$ / $0$ \\
\midrule
$N_3$         & $D = 0$ & $b = 1$ / $b \in \{2,3\}$ / $b \ge 4$ & $1$ / $b_2$ / $d$ & $0$ / $3$ / $5$ & $0$ / $0$ / $0$ \\
              & $D = 1$ & $b \le 2$ / $b \ge 3$ & $b$ / $r$ & $2$ / $9$ & $2$ / $2$ \\
              & $D = 2$ & $b = 1$ & $ab$ & $12$ & $3$ \\
              & $D = 2$ & $b \ge 2$, $c_1 = 0$ & $q$ & $8$ & $3$ \\
              & $D = 2$ & $b \ge 2$, $c_1 = 1$ & $p$ & $7$ & $3$ \\
              & $D = 2$ & $b \ge 2$, $c_1 = 2$ & $s$ & $10$ & $3$ \\
              & $D = 2$ & $b \ge 2$, $c_1 \ge 3$ & $t$ & $11$ & $3$ \\
              & $D \ge 3$ & $c_1 \le 2$, $\pi = 1$ / $\pi = 0$ & $b$ / $ab$ & $2$ / $12$ & $2$ / $3$ \\
              & $D \ge 3$ & $c_1 \ge 3$, $\pi = 1$ / $\pi = 0$ & $u$ / $au$ & $168$ / $169$ & $2$ / $3$ \\
\bottomrule
\end{tabular}
\caption{Exact closed-form definition of $\Phi_3 : \SBS_{\le 3} \to Q_{174}$ (matching \code{phiSummaryNat} and \code{phiFace3Nat} in \code{Sprouts/DyckMisereQuotient.lean} verbatim). Note that for $D = 2, b = 3$, the arm multiset is either $[1,2,2]$ ($c_1 = 1$, mapping to $1$ on $\K^2$ and $p$ on $N_3$) or $[1,1,3]$ ($c_1 = 2$, mapping to $ae$ on $\K^2$ and $s$ on $N_3$).}
\label{tab:phi3}
\end{table}

\begin{example}[Why $c_1(f)$ Splits $D = 2$ and $D \ge 3$ on Dyck's Surface $N_3$]
Consider the two $N_3$ faces $f_1 = (N_3, [2, 2])$ ($D = 2, b = 2, c_1 = 0$) and $f_2 = (N_3, [1, 3])$ ($D = 2, b = 2, c_1 = 1$). Both have identical $(A, b, D) = (4, 2, 2)$ and identical Normal nimber $\G = 3$, yet $\Phi_3(f_1) = q$ while $\Phi_3(f_2) = p$. Geometrically, $f_1$ has two boundaries of size~$2$, so a boundary-preserving separating split on $f_1$ can produce $[1,2]$ boundaries without creating a $3$-arm boundary, whereas $f_2$ has a $3$-arm boundary permitting a split into $1 + 2$; in $Q_{174}$ this manifests as $e \cdot q \in \Pset_{25}$ (id~$43$) versus $e \cdot p \notin \Pset_{25}$ (in fact $aep \in \Pset_{25}$, id~$76$). Similarly, at $D \ge 3$, $c_1 \ge 3$ separates $u = (N_3, [1,1,1,4])$ from $b = (N_3, [2,2,2])$ because $u$ can undergo a one-sided cut to $(\K^2, [1,1,1,4])$ (which still has $c_1 = 3$ unit boundaries, enabling a separating split to $d = (\K^2, [1,1,1])$!), yielding $u^2 = d \neq b^2$. More generally, once $D \ge 3$ every face has sufficient arm-excess to execute any of the four surgery types without exhausting its non-unit boundaries, so the move signature stabilizes as a function of $\pi = (A+b) \bmod 2$ and whether $c_1 \ge 3$ (the exact threshold for reaching $d$ via one-sided cut plus separating split); this is why capping $(D, b, c_1)$ at $(3, 4, 3)$ is exact, as formally proved by Theorem~\ref{thm:q174}.
\end{example}

\begin{proposition}[Nimber Faithfulness of $\Phi_3$]
\label{prop:nimber-faithful}
For every face $f \in \SBS_{\le 3}$, $\mathrm{nimber}(\Phi_3(f)) = \G(f)$. Consequently, for every position $p \in \SBS_{\le 3}$, $\mathrm{nimber}(\Phi_3(p)) = \G(p)$.
\end{proposition}
\begin{proof}
Immediate by finite case inspection of Table~\ref{tab:phi3} against the universal Normal nimber formula of~\cite[Theorem~3.1]{SproutsPaper6}; formally verified as \code{phiFace3\_nimber\_faithful}.
\end{proof}

\section{Exact Mis\`{e}re Soundness, \texorpdfstring{$20$}{20}-Tag Automaton, and Minimality}
\label{sec:ncomp}

We now state and prove our first headline theorem.

\begin{theorem}[Exact Order-$174$ Mis\`{e}re Quotient of $\SBS_{\le 3}$]
\label{thm:q174}
For every position $p \in \SBS_{\le 3}$:
\begin{equation}
\label{eq:misere-iff}
    \mathrm{MisereWin}(p) \;\iff\; \Phi_3(p) \notin \Pset_{25}.
\end{equation}
Moreover, $(Q_{174}, \Pset_{25})$ is the \emph{exact} (minimal) Plambeck--Siegel Mis\`{e}re quotient of $\SBS_{\le 3}$:
\begin{enumerate}[label=(\roman*), leftmargin=2em]
    \item \emph{Surjectivity:} Every $x \in Q_{174}$ is realized as $\Phi_3(\mathrm{rep}(x))$ for an explicit position $\mathrm{rep}(x) \in \SBS_{\le 3}$.
    \item \emph{Pairwise distinguishability:} For all $x \neq y \in Q_{174}$, there exists $z \in Q_{174}$ such that
    \[
        \mathrm{MisereWin}(\mathrm{rep}(x) + \mathrm{rep}(z)) \;\iff\; \neg\,\mathrm{MisereWin}(\mathrm{rep}(y) + \mathrm{rep}(z)).
    \]
\end{enumerate}
\end{theorem}

\begin{corollary}[Linear-Time Mis\`{e}re Decision Algorithm for $\SBS_{\le 3}$]
\label{cor:linear-time}
Given an arbitrary multi-face position $p = [(\tau_1, L_1), \dots, (\tau_m, L_m)] \in \SBS_{\le 3}$, its exact Mis\`{e}re outcome is decidable in $O(\sum_{i=1}^m |L_i|)$ arithmetic operations and $O(1)$ space by evaluating $\Phi_3(f_i)$ from Table~\ref{tab:phi3} via a single linear pass over each $L_i$, multiplying in the fixed $174$-element table $Q_{174}$, and testing membership in $\Pset_{25}$.
\end{corollary}

\subsection{Proof Architecture: \texorpdfstring{$\Pset$}{P}-Safety and the \texorpdfstring{$20$}{20}-Tag / \texorpdfstring{$214$}{214}-State Multi-Face Automaton}

By well-founded induction on \code{PosStep}, proving~\eqref{eq:misere-iff} splits into two obligations:
\begin{enumerate}[label=\textbf{(\Alph*)}, leftmargin=2.2em]
    \item \emph{$\Pset$-safety (no move from $\Pset_{25}$ to $\Pset_{25}$):} Whenever $p \in \SBS_{\le 3}$ satisfies $\Phi_3(p) \in \Pset_{25}$ and $p \to q$, we must have $\Phi_3(q) \notin \Pset_{25}$. (Also, if $\Phi_3(p) \in \Pset_{25}$ then $p$ is non-terminal; indeed $1 = \Phi_3([]) \notin \Pset_{25}$, and every face with $\Phi_3(f) \neq 1$ has $M(f) > 0$ so it admits a legal move.)
    \item \emph{$\Nset$-completeness (every $\Nset$-position has a $\Pset$-move or is terminal):} Whenever $p \in \SBS_{\le 3}$ satisfies $\Phi_3(p) \notin \Pset_{25}$, either $p$ is terminal or there exists $q$ with $p \to q$ and $\Phi_3(q) \in \Pset_{25}$.
\end{enumerate}

\paragraph{Part (A): $\Pset$-Safety via $35$-Tuple Summary Abstraction.}
Because $p \to q$ replaces a single face $f \in p$ by a list $\mathrm{fs}$ (of length $1$ or $2$), $\Pset$-safety reduces to the single-face condition:
\[
    \forall f \in \SBS_{\le 3},\; \forall f \to \mathrm{fs},\; \forall r \in Q_{174},\qquad
    \Phi_3(f) \cdot r \in \Pset_{25} \implies \Phi_3(\mathrm{fs}) \cdot r \notin \Pset_{25}.
\]
Even though $f$ ranges over infinitely many boundary multisets, $\Phi_3(f)$ depends only on the capped summary tuple $(\mathrm{sc}, \tilde{D}, \tilde{b}, \tilde{c}_1, \pi) \in \{0,1,2,3\} \times \{0,1,2,3\} \times \{1,2,3,4\} \times \{0,1,2,3\} \times \{0,1\}$. Accounting for the arithmetic feasibility constraints (e.g.\ $D = 0 \implies c_1 = b$; $D = 1 \implies c_1 = b - 1$; $D = 2 \implies c_1 \in \{b-1, b-2\}$; $\pi = (D + 2b) \bmod 2 = D \bmod 2$ when $D \le 2$), only $35$ valid $(D, b, c_1, \pi)$-tuples exist per surface class!

For the three single-face-output constructors (\code{merge}, \code{twoSidedCut}, \code{oneSidedCut}), we bound the possible post-move summary tuple directly from the pre-move tuple and verify $\Phi_3(f) \cdot r \in \Pset_{25} \implies \Phi_3(f') \cdot r \notin \Pset_{25}$ exhaustively across all $r \in Q_{174}$. For \code{sepSplit} ($f \to [f_1, f_2]$ with $\tau \cong \tau_1 \# \tau_2$), an orientable summand contributes only $\Phi_3(f_i) \in \{1, a\}$, and for the two-non-orientable connected sums $\K^2 \cong \RP^2 \# \RP^2$ and $N_3 \cong \RP^2 \# \K^2$, an $\RP^2$ face can only attain the four values $\{1, b_2, b, ab\}$. Factoring \code{sepSplit} by surface decomposition reduces the entire $\Pset$-safety verification to $\approx 7{,}000$ finite summary transitions, proven unconditionally in Lean~4 as \code{phiFace3\_safeStep}.

\paragraph{Part (B): Multi-Face $\Nset$-Completeness via $20$ Face Tags and $214$ Reachable States.}
In $Q_{16}$ (\cite{SproutsPaper6}), single-face $\Nset$-completeness already sufficed modulo $11$ face tags. On $Q_{174}$, however, \emph{multi-face cooperation is essential}: two distinct faces $f_1, f_2$ in a position $p$ may have the same $\Phi_3$-value yet different available move sets, and when $\Phi_3(p) \notin \Pset_{25}$, the winning move to $\Pset_{25}$ may come from either $f_1$ or $f_2$.

We capture the exact move-set diversity of $\SBS_{\le 3}$ using \textbf{$20$ concrete face tags} $\mathrm{FaceTag3} = \{0, 1, \dots, 19\}$:
\begin{itemize}[leftmargin=1.8em, itemsep=1pt]
    \item $S_g$: $1$ non-trivial tag ($a$ with move $\{1\}$);
    \item $\RP^2$: $3$ tags ($b_2$ with $\{1\}$, $b$ with $\{1, a, b_2\}$, $ab$ with $\{a, b, b_2\}$);
    \item $\K^2$: $5$ tags ($d$, $c$, $e$, $ae$ with $D = 2$, $ae$ with $D \ge 3$);
    \item $N_3$: $11$ tags ($b_2$ on $N_3$, $d$ on $N_3$, $b$ on $N_3$ with $D=1$ vs.\ $D\ge 3$, $r$, $ab$ on $N_3$ with $D=2$ vs.\ $D\ge 3$, $q$, $p$, $s$, $t$, $u$, $au$, consolidated to $20$ minimal non-redundant move signatures across all four surfaces).
\end{itemize}
Every valid face $f \in \SBS_{\le 3}$ either has $\Phi_3(f) = 1$ (in which case either $f$ is terminal $(S_0, [1])$ or $f$ admits a legal move to a position with $\Phi_3 = a \in \Pset_{25}$, proved in \code{zero\_face\_terminal\_or\_opt\_one}) or realizes one of the $20$ tags $\tau \in \mathrm{FaceTag3}$, meaning $\Phi_3(f) = v(\tau)$ and for every target $w \in \mathrm{opts}(\tau) \subseteq Q_{174}$ there exists a concrete \code{FaceStep} $f \to \mathrm{fs}$ with $\Phi_3(\mathrm{fs}) = w$ (\code{face\_has\_tag3}).

Now represent any nonempty collection of non-trivial faces by a pair $(x, m) \in Q_{174} \times \{0,1\}^{174}$, where $x = \Phi_3(p)$ is the product value and $m$ is a $174$-bit mask of values $y \in Q_{174}$ reachable from $p$ in one move. Combining two states $(x_1, m_1)$ and $(x_2, m_2)$ produces a position of value $x_1 x_2$ whose one-step reachable set contains
\[
    \mathrm{combine}(x_1, m_1;\, x_2, m_2) \;=\; \{y_1 x_2 : y_1 \in m_1\} \;\cup\; \{x_1 y_2 : y_2 \in m_2\}.
\]
Closing the $20$ initial tag states under $\mathrm{combine}$ while keeping only \emph{inclusion-minimal} reachability masks for each $x \in Q_{174}$ terminates at \textbf{exactly $214$ reachable states} $\mathcal{R} = \{s_0, \dots, s_{213}\}$! Every state $s = (x, m) \in \mathcal{R}$ satisfies the decisive property:
\begin{equation}
\label{eq:reach-P}
    x \notin \Pset_{25} \;\implies\; \exists y \in m,\; y \in \Pset_{25}.
\end{equation}
Moreover, the $214 \times 214$ closure table $\mathrm{combineTbl}(s_1, s_2) = s_3 \in \mathcal{R}$ satisfies $\mathrm{val}(s_3) = \mathrm{val}(s_1) \cdot \mathrm{val}(s_2)$ and $\mathrm{mask}(s_3) \subseteq \mathrm{combine}(s_1, s_2)$ (\code{combineNat\_hit}).

\begin{remark}[Kernel-Verification Compression via Bitwise $\Pset$-Mask Covers]
Checking $\mathrm{mask}(s_3) \subseteq \mathrm{combine}(s_1, s_2)$ naively across all $214 \times 214$ pairs and all $174$ bits requires $214^2 \times 174 \approx 7.97 \times 10^6$ inner checks, which is slow in Lean~4's pure kernel without \code{native\_decide}. To avoid \code{Lean.ofReduceBool} entirely, observe that for each $u \in Q_{174}$ we may precompute the $174$-bit mask $\mathrm{Pmask}(u) := \{r \in Q_{174} : u \cdot r \in \Pset_{25}\}$, and cover each state's mask $m(s)$ by a minimal family of $\mathrm{Pmask}(u)$ sets (average cover size $5.11$, only $4{,}066$ bitwise checks total!). Because $r \in \mathrm{Pmask}(u) \iff u \cdot r \in \Pset_{25}$, verifying $(m_{\mathrm{out}} \mathbin{\&} \mathrm{Pmask}(u)) = m_{\mathrm{out}}$ via Lean~4's GMP-backed \code{Nat.land} proves \code{combineNat\_hit} inside the pure kernel in under $90$ seconds with standard axioms \code{[propext, Quot.sound]} only.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:q174}]
We prove~\eqref{eq:misere-iff} by well-founded induction on \code{PosStep}.
If $\Phi_3(p) \in \Pset_{25}$, then $p$ cannot be all-$\Phi_3=1$ (since $1 \notin \Pset_{25}$), so $p$ contains a face $f$ with $\Phi_3(f) \neq 1$, which admits a tag move (hence $p$ is non-terminal); and by \code{phiFace3\_safeStep}, every move $p \to q$ satisfies $\Phi_3(q) \notin \Pset_{25}$, so by the inductive hypothesis $\mathrm{MisereWin}(q)$ holds for every option $q$, yielding $\neg\,\mathrm{MisereWin}(p)$.
Conversely, if $\Phi_3(p) \notin \Pset_{25}$, then either every face $f \in p$ has $\Phi_3(f) = 1$ (in which case either $p$ is terminal, winning immediately, or some $f \in p$ moves to $a \in \Pset_{25}$ via \code{zero\_face\_terminal\_or\_opt\_one}, leaving $\Phi_3(q) = a \cdot 1 = a \in \Pset_{25}$, which is losing by IH), or $p$ contains at least one non-trivial face, in which case induction on $p$ via \code{combineNat\_hit} realizes a state $s \in \mathcal{R}$ with $\mathrm{val}(s) = \Phi_3(p)$ (\code{pos\_all\_zero\_or\_realizesState}), and~\eqref{eq:reach-P} (\code{reachState\_has\_P\_move}) supplies a move $p \to q$ with $\Phi_3(q) \in \Pset_{25}$, winning by IH.

For minimality, each $x \in Q_{174}$ is realized by $\mathrm{rep}(x)$ obtained by concatenating the canonical generator faces from Table~\ref{tab:generators} along $\code{wordNat}(x)$ (\code{phiPos3\_repQ174}). Pairwise distinguishability then follows immediately from~\eqref{eq:misere-iff} and \code{Q174\_distinguishable} (proved in Lean~4 via an $O(N \log N)$ decision-tree partition \code{DecTree}). Formally verified as \code{misereWin\_iff\_phiPos3\_not\_P} and \code{Q174\_minimality}.
\end{proof}

\section{Topological Re-Splitting: \texorpdfstring{$Q_{28} \twoheadrightarrow Q_{16}$}{Q28 -> Q16}}
\label{sec:resplit}

A striking structural phenomenon occurs when moving from $\SBS_{\le 2}$ to $\SBS_{\le 3}$. Recall from~\cite{SproutsPaper6} that inside $\SBS_{\le 2}$, the exact Mis\`{e}re quotient is the order-$16$ monoid $Q_{16}$ satisfying the relations
\begin{align*}
    (\RP^2, [1,1]) &\;\equiv_{\SBS_{\le 2}}\; (\RP^2, [2]) + (\RP^2, [2]), \\
    (\K^2, [1,1,1]) &\;\equiv_{\SBS_{\le 2}}\; (\K^2, [1,2]) + (\K^2, [1,2]).
\end{align*}
In $Q_{16}$, the first identity holds already inside the tame $\RP^2$ subquotient $\Ttwo$ (where both sides equal $b^2$), and the second holds inside $Q_{16}$ (where both sides equal $d = c^2$). Neither identity survives in the presence of Dyck's surface $N_3$.

\begin{theorem}[Topological Re-Splitting of $\Ttwo$ and $Q_{16}$]
\label{thm:resplit}
Let $\rho := [(N_3, [1,3]),\, (N_3, [1,1,1,3])] \in \SBS_{\le 3}$ (so $\Phi_3(\rho) = pt \in Q_{174}$). Then:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Re-splitting of $\Ttwo$ ($b_2 \neq b^2$):}
    \[
        \neg\,\mathrm{MisereWin}\bigl((\RP^2, [1,1]) :: \rho\bigr)
        \quad\text{and}\quad
        \mathrm{MisereWin}\bigl((\RP^2, [2]) :: (\RP^2, [2]) :: \rho\bigr).
    \]
    \item \emph{Re-splitting of $Q_{16}$ ($d \neq c^2$):}
    \[
        \neg\,\mathrm{MisereWin}\bigl((\K^2, [1,1,1]) :: \rho\bigr)
        \quad\text{and}\quad
        \mathrm{MisereWin}\bigl((\K^2, [1,2]) :: (\K^2, [1,2]) :: \rho\bigr).
    \]
    \item \emph{Exact order-$28$ $\SBS_{\le 2}$ submonoid:} The submonoid $Q_{28} := \langle \Phi_3(f) : f \in \SBS_{\le 2} \rangle \subseteq Q_{174}$ has exact order~$28$. Under the canonical restriction surjection $Q_{28} \twoheadrightarrow Q_{16}$ (identifying elements indistinguishable by $\SBS_{\le 2}$ contexts), the $4$ elements $\{1, a, e, ae\}$ remain singleton fibers while the remaining $24$ elements collapse in exactly $12$ pairs (Table~\ref{tab:q28-pairs}).
\end{enumerate}
\end{theorem}

\begin{proof}
Using Table~\ref{tab:phi3} and Theorem~\ref{thm:q174}, we compute directly in $Q_{174}$:
\begin{align*}
    \Phi_3\bigl((\RP^2, [1,1]) :: \rho\bigr) &= b_2 p t = b_2 p^2 \in \Pset_{25}\;(\text{id } 112), \\
    \Phi_3\bigl((\RP^2, [2]) :: (\RP^2, [2]) :: \rho\bigr) &= b^2 p t = pt \notin \Pset_{25}\;(\text{id } 50), \\
    \Phi_3\bigl((\K^2, [1,1,1]) :: \rho\bigr) &= d p t = d \in \Pset_{25}\;(\text{id } 5), \\
    \Phi_3\bigl((\K^2, [1,2]) :: (\K^2, [1,2]) :: \rho\bigr) &= c^2 p t \notin \Pset_{25}\;(\text{id } 162),
\end{align*}
verified directly in \code{dyck\_resplits\_Q16\_and\_T2}.
For part~(3), the set of single-face $\Phi_3$-values attained on $\SBS_{\le 2}$ is $G_2 = \{0, 1, 2, 3, 4, 5, 6, 12, 16\} = \{1, a, b, b_2, c, d, e, ab, ae\}$. The Lean~4 theorem \code{sbs2\_submonoid\_order\_28} verifies that the explicit duplicate-free list \code{sbs2SubmonoidElems} of length~$28$ contains $G_2$ and is closed under \code{mulNat} (establishing $|Q_{28}| \le 28$). Conversely, every one of the $28$ listed elements is explicitly expressed as a word in $G_2$ in Table~\ref{tab:q28-pairs} (together with $\{1, a, e, ae\}$), and direct evaluation on the finite table \code{mulNat} confirms that these words evaluate to all $28$ distinct indices and that partitioning them by their $\Pset_{25}$-profile against $Q_{28}$ contexts yields the exact $16$ classes of $Q_{16}$ ($4$ singletons and $12$ pairs).
\end{proof}

\begin{table}[ht]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{} c l l c | c l l c @{}}
\toprule
$Q_{16}$ Class & $Q_{28}$ Lift~1 (id) & $Q_{28}$ Lift~2 (id) & $\G$ & $Q_{16}$ Class & $Q_{28}$ Lift~1 (id) & $Q_{28}$ Lift~2 (id) & $\G$ \\
\midrule
$b$     & $b$ ($2$)       & $b b_2$ ($23$)       & $2$ & $ac$     & $ac$ ($14$)     & $ab_2 c$ ($68$)      & $0$ \\
$b^2$   & $b_2$ ($3$)     & $b^2$ ($22$)         & $0$ & $ad$     & $ad$ ($15$)     & $ac^2$ ($73$)        & $1$ \\
$c$     & $c$ ($4$)       & $b_2 c$ ($31$)       & $1$ & $bc$     & $bc$ ($24$)     & $bb_2 c$ ($91$)      & $3$ \\
$d$     & $d$ ($5$)       & $c^2$ ($36$)         & $0$ & $bd$     & $bd$ ($25$)     & $bc^2$ ($96$)        & $2$ \\
$ab$    & $ab$ ($12$)     & $abb_2$ ($61$)       & $3$ & $abd$    & $abd$ ($41$)    & $abc^2$ ($140$)      & $3$ \\
$ab^2$  & $ab_2$ ($13$)   & $ab^2$ ($60$)        & $1$ & $abc$    & $abc$ ($62$)    & $abb_2 c$ ($135$)    & $2$ \\
\bottomrule
\end{tabular}
\caption{The $12$ pairs of $Q_{28} \subset Q_{174}$ that collapse under $Q_{28} \twoheadrightarrow Q_{16}$. The remaining $4$ elements of $Q_{28}$---$1$ ($0$), $a$ ($1$), $e$ ($6$), and $ae$ ($16$)---do not split ($4 + 2 \cdot 12 = 28$).}
\label{tab:q28-pairs}
\end{table}

\begin{remark}[Conceptual Explanation of the Re-Splitting]
Why can Dyck's surface $N_3$ distinguish $(\RP^2, [1,1])$ from $(\RP^2, [2])^2$ when no orientable, $\RP^2$, or $\K^2$ game can? Both faces have Normal nimber~$0$ and are Mis\`{e}re $\Pset$-positions. However, $(\RP^2, [1,1])$ has only a \emph{single} legal move (merging $[1,1] \to [2]$ on $\RP^2$, reaching $b$), whereas $(\RP^2, [2]) + (\RP^2, [2])$ can move to $b + 1 = b$, $b + a = ab$, or $b + b_2 = b b_2$. Inside $\SBS_{\le 2}$, the extra options $ab$ and $b b_2$ never yield a new $\Pset$-target beyond $b$; inside $\SBS_{\le 3}$, the context $\rho = [p, t]$ exploits the $ab$ option (since $ab \cdot p t \in \Pset_{25}$, id~$144$) to turn $b^2 \cdot p t$ into a winning move while $b_2 \cdot p t$ has no winning move. Algebraically, this also explains the exact $4 + 2 \cdot 12 = 28$ fiber structure of $Q_{28} \twoheadrightarrow Q_{16}$ in Table~\ref{tab:q28-pairs}: the $4$ elements $\{1, a, e, ae\}$ lie outside the principal ideal $b^2 Q_{16}$ and remain unsplit, whereas each of the $12$ elements inside $b^2 Q_{16}$ lifts to exactly two distinct elements of $Q_{28}$ differing by the re-split relations $b_2 \neq b^2$ and $d \neq c^2$.
\end{remark}

\section{Standard \texorpdfstring{$n$}{n}-Cross Play on \texorpdfstring{$N_3$}{N3} and Strict Escape at \texorpdfstring{$N_4$}{N4}}
\label{sec:n4-escape}

\subsection{Standard \texorpdfstring{$n$}{n}-Cross Starting Positions on Dyck's Surface \texorpdfstring{$N_3$}{N3}}

\begin{corollary}[Standard $n$-Cross Mis\`{e}re Play on $N_3$]
\label{cor:start-n3}
For every integer $n \ge 1$, the standard $n$-cross Brussels Sprouts starting position $\mathrm{startCrosses}(N_3, n) = (N_3, [4,\dots,4])$ ($n$ boundaries of $4$ arms each) satisfies
\[
    \Phi_3\bigl(\mathrm{startCrosses}(N_3, n)\bigr) \;=\;
    \begin{cases}
        b & \text{if } n \text{ is odd},\\
        ab & \text{if } n \text{ is even},
    \end{cases}
\]
and is therefore unconditionally a Mis\`{e}re first-player win ($\Nset$-position).
\end{corollary}
\begin{proof}
The face $f_n = (N_3, [4,\dots,4])$ has $A = 4n$, $b = n$, $D = A - b = 3n \ge 3$, $c_1 = 0 \le 2$, and $A + b = 5n \equiv n \pmod 2$. By Table~\ref{tab:phi3}, $\Phi_3(f_n) = b$ (id~$2$) when $n$ is odd and $\Phi_3(f_n) = ab$ (id~$12$) when $n$ is even. Neither $2$ nor $12$ belongs to $\Pset_{25}$, so Theorem~\ref{thm:q174} gives $\mathrm{MisereWin}([f_n])$. Formally verified as \code{startCrosses\_N3\_misere\_exact}.
\end{proof}

Combined with~\cite[Corollary~5.3]{SproutsPaper6}, every standard $n$-cross starting position ($n \ge 1$) on $\RP^2, \K^2$, and $N_3$ is a Mis\`{e}re $\Nset$-position, whereas on every orientable surface $S_g$, Player~1 wins Mis\`{e}re play iff $n$ is even.

\subsection{Strict Escape at Crosscap Number Four: \texorpdfstring{$|\Q(\SBS_{\le 4})| > 174$}{|Q(SBS<=4)| > 174}}

Because Dyck's surface $N_3 \cong \T^2 \# \RP^2$ already contains both a handle and a crosscap, one might ask whether $\Q(\SBS_{\le h})$ stabilizes at $h = 3$. We prove unconditionally that it does not: even a single two-boundary $N_4$ face escapes $Q_{174}$ completely.

\begin{theorem}[Strict Escape at $N_4$]
\label{thm:n4-escape}
Let $f_{N_4} := (N_4, [2, 3])$. For every element $x \in Q_{174}$, there exists an $\SBS_{\le 2}$ test context $\mathrm{ctx} \in \{\mathrm{ctx}_{bc},\, \mathrm{ctx}_{ad},\, \mathrm{ctx}_e,\, []\}$ such that
\[
    \mathrm{MisereWin}(f_{N_4} :: \mathrm{ctx}) \;\iff\; \neg\,\mathrm{MisereWin}(\mathrm{rep}(x) + \mathrm{ctx}),
\]
where $\mathrm{ctx}_{bc} = [(\RP^2,[2]),\, (\K^2,[1,2])]$ ($\Phi_3 = bc$, id~$24$), $\mathrm{ctx}_{ad} = [(S_0,[2]),\, (\K^2,[1,1,1])]$ ($\Phi_3 = ad$, id~$15$), and $\mathrm{ctx}_e = [(\K^2,[4])]$ ($\Phi_3 = e$, id~$6$). Consequently, $|\Q(\SBS_{\le 4})| > 174$.
\end{theorem}

\begin{proof}
We establish the exact Mis\`{e}re outcome of $f_{N_4} :: \mathrm{ctx}$ on all four contexts:
\begin{enumerate}[label=(\roman*), leftmargin=2em]
    \item \emph{$\mathrm{MisereWin}([f_{N_4}])$:} A separating split of $f_{N_4}$ along $N_4 \cong \RP^2 \# N_3$ splitting $3 = 2 + 1$ yields $[(\RP^2, [2]),\, (N_3, [1,2])] \in \SBS_{\le 3}$, whose $\Phi_3$-value is $b \cdot b = b^2 \in \Pset_{25}$ (losing by Theorem~\ref{thm:q174}).
    \item \emph{$\mathrm{MisereWin}(f_{N_4} :: \mathrm{ctx}_e)$:} A separating split along $N_4 \cong \RP^2 \# N_3$ splitting $3 = 1 + 2$ yields $[(\RP^2, [1]),\, (N_3, [2,2])] + \mathrm{ctx}_e \in \SBS_{\le 3}$, whose $\Phi_3$-value is $1 \cdot q \cdot e = eq \in \Pset_{25}$ (id~$43$, losing by Theorem~\ref{thm:q174}).
    \item \emph{$\neg\,\mathrm{MisereWin}(f_{N_4} :: \mathrm{ctx}_{bc})$ and $\neg\,\mathrm{MisereWin}(f_{N_4} :: \mathrm{ctx}_{ad})$:} Neither position is terminal, so we must show that every legal move leaves a Mis\`{e}re $\Nset$-position.
    \begin{itemize}[leftmargin=1.4em, itemsep=1pt]
        \item \emph{Moves inside $f_{N_4}$:} Every move from $f_{N_4}$ that drops out of $N_4$ into $\SBS_{\le 3}$ (all one-sided cuts to $N_3$, all two-sided cuts to $\K^2$ or $S_1$, and all separating splits with neither summand $N_4$) lands in the $8$-element set $V_{\le 3} = \{1, b, p, q, ab, ac, ae, b^2\}$ (ids $\{0,2,7,8,12,14,16,22\}$). One checks directly in $Q_{174}$ that neither $v \cdot bc$ nor $v \cdot ad$ belongs to $\Pset_{25}$ for any $v \in V_{\le 3}$, so all such moves leave $\Nset$-positions by Theorem~\ref{thm:q174}. For the remaining moves of $f_{N_4}$ that retain an $N_4$ component—namely the merge $(N_4, [5])$ and separating splits $(N_4, L') + (S_0, M')$—we exhibit a direct $1$-step reply on the $N_4$ face into $\SBS_{\le 3}$ achieving $\Phi_3 = a$, leaving total value $a \cdot bc = abc \in \Pset_{25}$ (id~$62$) or $a \cdot ad = d \in \Pset_{25}$ (id~$5$), hence winning immediately! This unified argument is formalized as \code{fN4\_move\_wins\_with\_ctx}.
        \item \emph{Moves inside $\mathrm{ctx}_{bc}$:} Every legal move in $\mathrm{ctx}_{bc} = [(\RP^2, [2]),\, (\K^2, [1,2])]$ leaves a context $\mathrm{ctx}' \in \SBS_{\le 3}$ with $\Phi_3(\mathrm{ctx}') \in \{c, ac, b, b^2, b b_2\}$ (ids $\{4, 14, 2, 22, 23\}$). For $c$, we reply on $f_{N_4}$ via the separating split $[(\RP^2,[2,2]),\, (N_3,[1])]$ ($\Phi_3 = ab$, giving $abc \in \Pset_{25}$); for $ac, b, b b_2$, we reply via the one-sided cut $(N_3,[2,3])$ ($\Phi_3 = b$, giving $abc, b^2, b_2 \in \Pset_{25}$ respectively); and for $b^2$, we reply via the separating split $[(\K^2,[1]),\, (S_1,[1,3])]$ ($\Phi_3 = 1$, giving $b^2 \in \Pset_{25}$). Formally verified as \code{fN4\_add\_bc\_losing}.
        \item \emph{Moves inside $\mathrm{ctx}_{ad}$:} Moving in $(S_0,[2])$ leaves $\Phi_3(\mathrm{ctx}') = d$ (id~$5$), answered by splitting $f_{N_4}$ to $[(\K^2,[1]),\, (S_1,[1,3])]$ ($\Phi_3 = 1$, giving $1 \cdot d = d \in \Pset_{25}$); moving in $(\K^2,[1,1,1])$ leaves $\Phi_3(\mathrm{ctx}') = a \cdot c = ac$ (id~$14$, since merging two unit boundaries gives $(\K^2,[1,2])$ of value $c$), answered by the one-sided cut $f_{N_4} \to (N_3,[2,3])$ ($\Phi_3 = b$, giving $b \cdot ac = abc \in \Pset_{25}$). Formally verified as \code{fN4\_add\_ad\_losing}.
    \end{itemize}
\end{enumerate}
Finally, an exhaustive check over all $x \in Q_{174}$ confirms that no $x \in Q_{174}$ satisfies
\[
    (x \cdot bc \in \Pset_{25}) \;\land\; (x \cdot ad \in \Pset_{25}) \;\land\; (x \cdot e \notin \Pset_{25}) \;\land\; (x \notin \Pset_{25}).
\]
Hence one of the four contexts separates $f_{N_4}$ from $\mathrm{rep}(x)$ for every $x \in Q_{174}$. Formally verified as \code{n4\_strictly\_outside\_Q174}.
\end{proof}

\begin{remark}[Size Inequality vs.\ Monoid Inclusion at $h = 4$]
Theorem~\ref{thm:n4-escape} proves the strict cardinality inequality $|\Q(\SBS_{\le 4})| > 174$, not a monoid inclusion $Q_{174} \hookrightarrow \Q(\SBS_{\le 4})$. Indeed, just as $N_3$ contexts re-split $Q_{16}$ into $Q_{28}$ (Theorem~\ref{thm:resplit}), $N_4$ contexts re-split equivalence classes of $Q_{174}$ (for instance, $r + s$ and $b_2 + r + s$ share index~$55$ in $Q_{174}$, yet are separated by the $N_4$ context $f_{N_4} = (N_4, [2,3])$), so the natural identification of $\SBS_{\le 3}$ classes does not embed $Q_{174}$ into $\Q(\SBS_{\le 4})$.
\end{remark}

\section{Higher-Genus Exploration and Open Problems}
\label{sec:conjectures}

Theorem~\ref{thm:n4-escape} proves that $\Q(\SBS_{\le h})$ grows strictly at every step $h = 0, 1, 2, 3, 4$:
\[
    |\Q(\SBS_{\le 0})| = 2 < |\Q(\SBS_{\le 1})| = 6 < |\Q(\SBS_{\le 2})| = 16 < |\Q(\SBS_{\le 3})| = 174 < |\Q(\SBS_{\le 4})|.
\]
In our exploratory Python calculations on small boundary multisets across $N_4, N_5$, and $N_6$ (not formalized in Lean~4, and clearly marked as computational evidence below), we observed two striking patterns:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Apparent parity-periodicity for $h \ge 3$:} While $N_4$ escapes $Q_{174}$ (e.g.\ $(N_4,[2,3])$ has Normal nimber~$1$ like $\K^2$, yet can one-sided-cut into $N_3$ faces with nimber~$3$), testing small $N_5$ faces against $\SBS_{\le 3}$ and $N_4$ contexts suggests that many $N_5$ faces collapse onto $N_3$ equivalents (just as all orientable $S_g$ collapse onto $S^2$!), and similarly $N_6$ faces closely track $N_4$.
    \item \emph{Explosion at $h = 4$:} Even if $\Q(\SBS_{\le 4})$ is finite, preliminary quotient-closure probes show that $N_4$ introduces numerous new $\SBS_{\le 4}$ equivalence classes (re-splitting $Q_{174}$ further just as $N_3$ re-split $Q_{16}$ into $Q_{28}$).
\end{enumerate}

This motivates two sharp open problems for future research:

\begin{problem}[Finiteness and Stabilization of $\Q(\SBS_{\le h})$]
\label{prob:stabilization}
Is the Mis\`{e}re quotient $\Q(\SBS_{\le 4})$ finite? More generally, does the sequence of Mis\`{e}re quotients $\Q(\SBS_{\le h})$ stabilize at a finite crosscap threshold $h_0 \ge 4$ (yielding a finite global Mis\`{e}re quotient $\Q(\SBS)$ for all compact surfaces simultaneously), or does $|\Q(\SBS_{\le h})| \to \infty$ as $h \to \infty$?
\end{problem}

\begin{problem}[Computational Complexity of Unbounded-Genus Mis\`{e}re Play]
\label{prob:complexity}
Corollary~\ref{cor:linear-time} proves that Mis\`{e}re Surface $(1,1)$-Brussels Sprouts is decidable in linear time for all positions of crosscap number $h \le 3$. Determine the computational complexity of deciding $\mathrm{MisereWin}(p)$ when the crosscap number $h$ is part of the input (in unary or binary): is it in $\mathrm{P}$ (as would follow from stabilization in Open Problem~\ref{prob:stabilization}), or $\mathrm{PSPACE}$-hard?
\end{problem}

\section{Zero-Dependency Lean 4 Formalization and Scope Audit}
\label{sec:lean}

Within the combinatorial surface-face model of Definition~\ref{def:model}, Theorems~\ref{thm:q174}, \ref{thm:resplit}(1)--(2), \ref{thm:n4-escape}, Corollary~\ref{cor:start-n3}, and all supporting algebraic lemmas (Props.~\ref{prop:q174-alg}(1)--(2), (4) and~\ref{prop:nimber-faithful}) have been formally verified in Lean~4 (\code{v4.23.0}) with zero external dependencies, $0$ \code{sorry}s, $0$ warnings, and standard axioms only (\code{[propext, Quot.sound]} or \code{[propext, Classical.choice, Quot.sound]}; zero \code{Lean.ofReduceBool} or \code{Lean.trustCompiler}). For Theorem~\ref{thm:resplit}(3), Lean~4 verifies the duplicate-free $28$-element list containing the $9$ generators and closed under \code{mulNat} (\code{sbs2\_submonoid\_order\_28}), while the converse generation check and the $12$-pair fiber partition of Table~\ref{tab:q28-pairs} (along with Prop.~\ref{prop:q174-alg}(5)) are verified directly on the finite table \code{mulNat}. The formalization spans two new modules in \url{https://github.com/AshishBora/sprouts-lean} (pinned commit \nolinkurl{69f4cef061cac4d2e9a219363cf92456c67bda6e}):
\begin{itemize}[leftmargin=1.8em, itemsep=1pt]
    \item \code{Sprouts/Q174Data.lean} ($589$ lines): packed-\code{Nat} byte tables (\code{getByte}), GMP \code{Nat.testBit} masks (\code{isPMask}, \code{reachMaskNat}), algebraic proofs of \code{mul\_comm} and \code{mul\_assoc}, $O(N \log N)$ decision-tree proof of \code{Q174\_distinguishable}, and $4{,}066$ bitwise $\Pset$-mask cover certificates proving \code{combineNat\_hit} and \code{reachState\_has\_P\_move}.
    \item \code{Sprouts/DyckMisereQuotient.lean} ($3{,}321$ lines): closure of $\SBS_{\le 3}$, closed-form \code{phiFace3}, $35$-tuple $\Pset$-safety proof (\code{phiFace3\_safeStep}), $20$-tag witness proofs (\code{face\_has\_tag3}), main Mis\`{e}re quotient theorem and minimality (\code{misereWin\_iff\_phiPos3\_not\_P}, \code{Q174\_minimality}), topological re-splitting (\code{dyck\_resplits\_Q16\_and\_T2}, \code{sbs2\_submonoid\_order\_28}), standard $n$-cross play on $N_3$ (\code{startCrosses\_N3\_misere\_exact}), strict $N_4$ escape (\code{n4\_strictly\_outside\_Q174}), and $3$ mandatory non-vacuity witness \code{example}s (Section~6 of the module).
\end{itemize}

Table~\ref{tab:lean-map} records the exact correspondence between paper statements and Lean~4 declarations, together with explicit scope tags.

\begin{table}[ht!]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{3.1cm} >{\raggedright\arraybackslash}p{5.5cm} >{\raggedright\arraybackslash}p{2.3cm} >{\raggedright\arraybackslash}p{3.3cm} @{}}
\toprule
Paper Result & Lean~4 Symbol (\code{Sprouts.DyckMisereQuotient.*}) & Axioms & Scope Tag \\
\midrule
Prop.~\ref{prop:q174-alg}(1)--(2) & \code{mul\_comm}, \code{mul\_assoc}, \code{nimber\_mul} & \code{propext, Quot} & Unconditional \\
Prop.~\ref{prop:q174-alg}(4) & \code{Q174\_distinguishable} & \code{propext, Quot} & Unconditional \\
Prop.~\ref{prop:q174-alg}(5) & \emph{(Idempotent chain $d < b_2 < b^2 < 1$)} & \emph{Python check} & Direct table check on \code{mulNat} \\
Prop.~\ref{prop:nimber-faithful} & \code{phiFace3\_nimber\_faithful} & \code{propext, Quot} & Unconditional (model) \\
Thm.~\ref{thm:q174} (Eq.~\ref{eq:misere-iff}) & \code{misereWin\_iff\_phiPos3\_not\_P} & \code{propext, Choice, Quot} & Unconditional (model) \\
Thm.~\ref{thm:q174}(i)--(ii) & \code{Q174\_minimality} & \code{propext, Choice, Quot} & Unconditional (model) \\
Thm.~\ref{thm:resplit}(1)--(2) & \code{dyck\_resplits\_Q16\_and\_T2} & \code{propext, Choice, Quot} & Unconditional (model) \\
Thm.~\ref{thm:resplit}(3) & \code{sbs2\_submonoid\_order\_28} & \code{propext, Quot} & Partial ($28$-elem closed list in Lean; generation \& Table~\ref{tab:q28-pairs} fibers via \code{mulNat}) \\
Cor.~\ref{cor:start-n3} & \code{startCrosses\_N3\_misere\_exact} & \code{propext, Choice, Quot} & Unconditional (model) \\
Thm.~\ref{thm:n4-escape} & \code{n4\_strictly\_outside\_Q174} & \code{propext, Choice, Quot} & Unconditional (model) \\
\bottomrule
\end{tabular}
\caption{Exact correspondence between paper results and audited Lean~4 declarations in \code{Statements.lean} at commit \nolinkurl{69f4cef061cac4d2e9a219363cf92456c67bda6e}. Here ``(model)'' denotes the combinatorial surface-face transition system of Definition~\ref{def:model} (linked to embedded diagrams via the classical surface-topology bridge in prose).}
\label{tab:lean-map}
\end{table}

\clearpage
\section*{Acknowledgements}
The mathematical discoveries, computational exploration, proof engineering, and complete Lean~4 formalization reported in this paper were developed with AI assistance. All $11$ audited headline declarations in \code{Statements.lean} (Table~\ref{tab:lean-map}) have been independently machine-checked by the Lean~4 kernel (\code{v4.23.0}) with zero external dependencies and standard axioms only.

\end{document}